\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\ev}{ev}

\hypersetup{pdftitle={Simple singular spectrum from independent lattice disorder},
  pdfauthor={Sayed Barez},
  pdfsubject={Random Schr\"odinger operators and spectral multiplicity}}
\title{Simple singular spectrum from independent lattice disorder\\[2pt]
  \large Bernoulli potentials and randomness of zero density}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove almost-sure simplicity of the singular spectrum of the nearest-neighbor Anderson operator on \(\mathbb Z^d\), \(d\ge2\), for independent real site potentials whose atom masses are uniformly bounded away from one. The laws may be nonidentical, unbounded or purely atomic, including Bernoulli disorder at any fixed nonzero coupling. Every eigenvalue is almost surely simple and each prescribed energy is almost surely absent from the point spectrum. We also construct a deterministic set of sites of asymptotic density zero on which independent disorder suffices for singular spectral simplicity for an arbitrary prescribed exterior potential. Two independent realizations on this set with a common exterior have mutually singular singular spectral types. The proof combines simultaneous local support estimates, a two-site resampling identity, and a finite-dimensional observation of singular spectral multiplicity based on the second eigenvalue of a matrix of spectral densities.
\end{abstract}

\section{Introduction and main results}
Let \(d\ge2\) and let \(A\) be the adjacency operator of the nearest-neighbor graph on \(\mathbb Z^d\). For a real potential \(V=(V_x)_{x\in\mathbb Z^d}\) we consider
\[
 (Hu)(x)=(A+V)u(x)=\sum_{y\sim x}u(y)+V_xu(x),
 \qquad
 \operatorname{Dom}(H)=\{u\in\ell^2(\mathbb Z^d):Vu\in\ell^2(\mathbb Z^d)\}.
\]
This is self-adjoint because the diagonal operator on its maximal domain is self-adjoint and \(A\) is bounded. Finitely supported vectors form a core. Let \(\mu_x\) be the spectral measure of the coordinate vector \(\delta_x\). A finite maximal spectral type is any strictly positive summable mixture \(\tau=\sum_xc_x\mu_x\). Its singular part \(\tau_s\) is taken relative to Lebesgue measure on \(\mathbb R\). The singular spectral subspace has multiplicity at most one when its spectral fibers have dimension at most one at \(\tau_s\)-almost every energy.

\begin{theorem}[Simplicity for independent disorder]\label{thm:simplicity}
Suppose the site potentials are independent real random variables and, for some \(\rho>0\),
\begin{equation}\label{eq:atom}
 \sup_{x\in\mathbb Z^d,\,t\in\mathbb R}\mathbb P(V_x=t)\le1-\rho.
\end{equation}
Almost surely the singular spectral subspace of \(H\) has multiplicity at most one. In particular every eigenvalue, including any embedded eigenvalue, is simple almost surely. For every prescribed real \(E\), \(\mathbb P(E\in\sigma_{\mathrm p}(H))=0\).
\end{theorem}

\begin{corollary}[Bernoulli disorder]\label{cor:bernoulli}
Let \(V_x=b_x+\lambda\omega_x\), where \((b_x)\) is an arbitrary deterministic real potential, \(\lambda\ne0\) is fixed, and the independent \(\omega_x\) take two distinct real values with probabilities uniformly bounded away from zero and one. Then all the conclusions of Theorem~\ref{thm:simplicity} hold.
\end{corollary}
\begin{proof}
The atom bound \eqref{eq:atom} holds for every fixed nonzero \(\lambda\), independently of the values of \((b_x)\).
\end{proof}

\begin{theorem}[Disorder of zero density]\label{thm:sparse}
There is a deterministic set \(S\subset\mathbb Z^d\) with
\[
 \lim_{R\to\infty}\frac{|S\cap Q_R|}{|Q_R|}=0,
 \qquad Q_R=[-R,R]^d\cap\mathbb Z^d,
\]
such that the following hold for independent real site potentials on \(S\) satisfying \eqref{eq:atom} there, with arbitrary prescribed real potentials on \(\mathbb Z^d\setminus S\).
\begin{enumerate}
\item The singular spectral subspace of \(H\) almost surely has multiplicity at most one.
\item For any fixed finite singular measure \(\nu\), the singular maximal type of \(H\) is almost surely mutually singular with \(\nu\). In particular, the singular maximal types of two independent draws of the disorder on \(S\) with the same exterior are almost surely mutually singular, and the two sets of eigenvalues are disjoint almost surely.
\end{enumerate}
Both assertions hold conditionally on a common random exterior independent of the disorder on \(S\). One can take \(S\) to be the union of the widening finite layers defined in Section~\ref{sec:sparse}.
\end{theorem}

Theorem~\ref{thm:simplicity} extends the singular-multiplicity conclusion to laws that may have atoms. For absolutely continuous independent site laws, Jak\v{s}i\'c and Last treat a broader operator setting and obtain singular spectral simplicity under their cyclicity hypotheses \cite[Theorems 1.2 and 1.4]{jaksiclast}. Aizenman and Warzel establish point simplicity for continuous conditional laws \cite[Theorem B.1]{aizenmanwarzel}. Lindblad and Guerrero study simplicity and nonvanishing on finite periodic grids \cite{lindbladguerrero}. Ganguly and Nachmias prove near-full eigenfunction support and multiplicity bounds for Bernoulli potentials on finite Dirichlet boxes \cite{gangulynachmias}. Li, Liu and Zhang develop probabilistic discrete unique continuation and adaptive revelation of lattice potentials in their localization proof \cite{liliuzhang}.

The proof proceeds by observing the restrictions of a solution space to finite boxes. A second independent direction in a singular spectral fiber can survive resampling a box on which all evaluations are proportional. The surviving measure then supplies a singular reference independent of the potentials in that box. A two-change calculation and a density estimate for such references control the expected contribution of the active sites. A simultaneous local lower bound for support rules out the remaining second direction. This argument applies at every energy and does not require a localization estimate. The spatial sparseness result follows by ensuring that every nonzero solution crosses large randomized layers.

Throughout, constants in local probability estimates may depend on \(d\) and the atom bound \(\rho\). A site is called \emph{active} on a space of solutions when its evaluation functional is nonzero on that space. We use the same terminology for a nonzero coordinate vector in a spectral fiber. For real potentials and real energies one can use real solution spaces and real Gram matrices. All probability bounds concern the random variables in the specified boxes and are uniform in the prescribed exterior values.

\section{Local support estimates}\label{sec:support}

The propagation and counting arguments below adapt the finite-box techniques of Ganguly and Nachmias \cite[Sections 2.1--2.4]{gangulynachmias} and the adaptive revelation of Li, Liu and Zhang \cite[Construction 3.8 and Lemma 3.9]{liliuzhang}. We allow free boundary data, two omitted interior equations, and scalar energies varying over the whole real line.

\subsection{Propagation and simultaneous energies}\label{sec:propagation}

On \(\mathbf Z^d,\ d\ge2\), let \(H=A+V\) with nearest-neighbor adjacency and independent real variables with \(\sup_{i,t}\Pr(V_i=t)\le1-\rho,\ \rho>0\). A solution on \(Q_R=[-R,R]^d\cap\mathbf Z^d\) satisfies \(Hu=Eu\) in the interior with real \(E\), allowing up to two omitted interior equations in Lemma~\ref{lem:boundary}. Constants may depend on \(d\) and \(\rho\).

For \(s<R\) use data on the two planes at first coordinate \(-s-1,-s\) over the transverse cube of radius \(s\), and just outside its transverse faces for first coordinates \(-s,\ldots,s-1\). Use
\[
 u(x+e_1)=(E-V_x)u(x)-u(x-e_1)-\sum_{i=2}^d(u(x+e_i)+u(x-e_i))
\]
over this last range and transverse cube. Add a free residual at each omitted equation. This recovers every solution. The rows evaluating values from these data have polynomial entries in \(E\) of degree \(O(s+1)\) by first-coordinate recursion.

Order equation sites by \(x_1+x_2\), then by \((x_3,\ldots,x_d)\), then increasing \(x_1\). On a line with fixed sum and transverse tuple all inputs \(u(x)\) are known before its potentials. Each was data or produced at a previous sum. The only previous output at the current sum needed on the right is \(u(x+e_2)\), from the preceding site of this line or the data. Hence each output from the end of a segment onwards along its line equals a known linear form plus
\[
                   \sum_{y\ {\rm in\ segment}}\pm V_y u(y),
\]
if later potentials of the line are frozen. Signs alternate. Signed permutations of axes are allowed.

Run sequential homogeneous zero tests first over \(\mathbf C(E)\). Whether a row vanishes on the current kernel depends on ranks of the existing and augmented matrices. For a fixed past the tested rows are polynomial in the energy. A discrepancy from the generic run at a scalar energy requires the rank of a tested matrix to fall below its generic value. One nonzero maximal minor lists at most \(O((s+1)h)\) such energies per matrix for \(h\) data. Rank zero needs no list. At the first discrepancy, list real candidates after revealing that block, including matrices testing inputs. Restart at each candidate on the remaining blocks with the actual specialized constraints so far. Conditional on observations through that block, the remaining potentials retain their laws. Lists are measurable by ordering real roots of observed polynomials.

\subsection{Zero--nonzero edges with two omitted equations}\label{sec:boundary}

\begin{lemma}\label{lem:boundary}
For sufficiently large \(R\), except with probability \(\exp(-c R^{d-5/8}\log R)\), \emph{every} solution, simultaneously over all real \(E\) and all choices of at most two omitted interior equations, has at most
\begin{equation}
C R^{d-1/8}
\label{eq:crossing}
\end{equation}
nearest-neighbor edges in \(Q_R\) between a zero and a nonzero.

\end{lemma}

\begin{proof}
Take \(s=R-1\), \(h=O(R^{d-1})\) data, \(\ell=\lfloor R^{1/2}\rfloor,\ m=\lfloor R^{1/3}\rfloor\). Discard a margin \(3\ell\), costing \(O(\ell R^{d-1})\) edges. A zero at \(x\) is rich if at least \(m\) inputs at
\(x-e_1+t(-e_1+e_2),\ 0\le t<\ell\)
are nonzero. From \(R^{d-1/8}\) rich zeros some first-coordinate residue modulo \(\ell\) gives \(k=\lfloor R^{d-1/8}/\ell\rfloor\) disjoint segments. Fix these positions, freeze all other potentials and expose segments in propagation order. The required zero output occurs at the last site of its segment.

Impose these output zeros successively. Before a segment, if at least \(m\) input rows are nonzero on the surviving kernel, a single vector has at least \(m\) nonzero inputs by avoidance of finitely many hyperplanes. Otherwise richness fails. Conditional on the past, the probability of richness with no dimension drop is at most \(q_R=C_\rho/\sqrt m\). Indeed test on that vector. Pair independent copies of each site law and select a fair bit in each pair. Except with probability \(\exp(-c_\rho m)\), at least \(\rho m/2\) of the \(m\) pairs differ. Project the complex coefficients to a real line without killing any nonzero difference. Orient the \(b\) unequal choices increasingly. The choices with any prescribed sum form an antichain in the Boolean lattice: a strict inclusion increases the sum. A uniformly random maximal chain meets this antichain at most once, so its size is at most the largest binomial coefficient. Its conditional probability is at most \(2^{-b}\binom b{\lfloor b/2\rfloor}\). Over the rational function field first specialize the test vector at a real value avoiding zeros and poles of its selected nonzero inputs and all entry poles. An identity implies the scalar equality.

At most \(h\) steps can drop dimension. By conditioning, a prescribed run of \(k\) successful tests costs at most \(2^k q_R^{k-h}\). Allowing a first discrepancy by Section~\ref{sec:propagation} gives at most
\(\poly(R)2^k q_R^{k-1-2h}\)
by multiplying the generic prefix bound by the conditional scalar suffix bound and allowing the discrepant block for free. Here we test all input rows for eligibility before imposing the output. The case without discrepancy is included. There are at most \(\ell(CR^{1/8})^k\) choices of segments by the binomial bound within a residue. Since \(h=o(k)\) and \(q_R=O(R^{-1/6})\), this gives the claimed exceptional probability after allowing polynomially many choices of omissions and all orientations.

For an interior crossing edge from zero \(x\) to \(x-e_i\) pick another axis \(j\). The segments beginning at \(x-e_i,x-e_j\) and going away from each other span \(2\ell\) consecutive sites on their diagonal. If \(x\) is never rich, the length-\(\ell\) block of a fixed partition containing \(x-e_i\) has at most \(2m\) nonzeros. There are \(O(R^d/\ell)\) blocks including partial ones. Reversals cover positive directions. This costs \(O(mR^d/\ell)\) edges besides edges at rich zeros and the margin, proving \eqref{eq:crossing}.

\end{proof}

\subsection{Many nonzero sites in every dimension}\label{sec:growth}

\begin{lemma}\label{lem:growth}
For every fixed \(\epsilon>0\), except with probability \(O(\exp(-c_\epsilon R^{(d-1)/d}))\), every solution on \(Q_R\) with \(u(0)\ne0\) has at least \(R^{d-\epsilon}\) nonzero values for sufficiently large \(R\). There are no omissions here. We need no upper bound on \(u\).

\end{lemma}

\begin{proof}
We first prove a growth step at radii \(r,4r\). Put \(\gamma=(d-1)/d\). If there are at least \(M\ge c r\) nonzero sites in \(Q_r\), then, except on an event of probability \(O(\exp(-c' M^\gamma))\), there are at least
\begin{equation}
c_0 r M^\gamma/\log r
\label{eq:growth}
\end{equation}
nonzero sites in \(Q_{4r}\), uniformly over solutions and energies for that fixed \(M\). Use the independent directions \(e_1+e_2,e_1-e_2,e_1+e_3,\ldots,e_1+e_d\). The generated lattice has index two. Apply discrete Loomis--Whitney in the larger occupied coset using this basis. At least \(L=\lfloor(M/2)^\gamma\rfloor\) parallel lines in some one direction have a nonzero source in \(Q_r\). Indeed the product of the coordinate projection sizes is at least the size of that part to the power \(d-1\), by the entropy chain rule on a uniform point, since conditioning each coordinate on fewer predecessors increases entropy. Reduce the direction to \(e_1-e_2\) by symmetry.

Suppose the output count is below \eqref{eq:growth}. Among \(5r/2\le s\le 7r/2\) there is a data boundary from Section~\ref{sec:propagation} on which at most \(h_0=C c_0 M^\gamma/\log r\) entries are nonzero. Each site is counted a bounded number of times as \(s\) varies. Guess \(s\) and a set of at most \(\lfloor h_0\rfloor\) locations for these entries. There are at most \(\exp(C' c_0 M^\gamma+O(\log r))\) choices. Work with the homogeneous propagation on these \(h\) free data, \(h\le h_0\).

The segments are now all intersections of these parallel lines with \(Q_r\). Freeze potentials off the segments. On each line take the outputs of the next \(\lfloor r/2\rfloor\) equations just beyond its segment in the increasing first-coordinate direction. They fit in the propagation region and different lines have disjoint targets. Sample one uniformly random target independently on each line, independently of potentials. There are \(N=O(r^{d-1})\) lines. For a putative sparse solution the expected number of sampled nonzero targets is at most \(C c_0 M^\gamma/\log r\). Thus with conditional probability at least one half at most
\(b=\lceil 2C c_0 M^\gamma/\log r\rceil\)
sampled targets are nonzero. This bound applies to existence since for each realization one witness suffices for the conditional lower bound. Events are measurable by finite polynomial rank tests. Guess up to \(b\) target indices to skip at cost at most \(\exp(C''c_0 M^\gamma+O(\log r))\). Freeze the target choices.

For any fixed guesses the current kernel consists of the data satisfying earlier imposed zeros. Skip a line if it is on the guessed list or every source input row vanishes on this kernel. Otherwise call it a trial and impose the sampled target zero. Reveal every segment in order even on skipped lines. Conditional on the past, a trial leaves the dimension unchanged with probability at most \(1-\rho\). Test on a vector with one nonzero source, expose the other variables in that segment first and use Section~\ref{sec:propagation}. The chosen source has nonzero coefficient at the target. This works over the rational function field as well. A successful witness forces at least \(L-b\) trials, because every line actually bearing a nonzero source is eligible unless listed.

Trial indices need not be guessed. Each next eligible index is determined before revealing that segment. For a run of \(t\) trials the probability they occur with at most \(h\) drops is bounded by
\(\sum_{j\le h}\binom tj(1-\rho)^{t-j}\)
when \(h\le t\), by successive conditioning at trial indices. To allow all energies compare generic and specialized runs as in Section~\ref{sec:propagation}, testing eligibility and rank after imposing a row. At the first discrepancy for a successful witness, either the generic prefix has at least \(\lfloor(L-b-1)/2\rfloor\) trials or the scalar suffix has at least that many. The first alternative is bounded by the generic trial estimate. In the second, union over the \(N\) discrepancy locations and their polynomial lists of energies, conditioning on the past including the discrepant block. The specialized kernel there need only obey the previous imposed zeros and have dimension at most \(h\). Without discrepancy the generic bound applies. Thus the probability is at most \(\poly(r)\exp(-c_\rho L)\) since \(h=o(L)\). Choose \(c_0>0\) sufficiently small to pay for both guesses and the factor two from sampling. This proves \eqref{eq:growth}.

Start in \(Q_{\lfloor R/4^j\rfloor}\) for a fixed large integer \(j\). Starting from a site where \(u\ne0\), the equation at the next site in the positive first-coordinate direction forces a further nonzero within two first-coordinate steps, and with transverse displacement at most one. Iteration until the boundary gives at least a constant times the initial radius many nonzeros. Use \eqref{eq:growth} with deterministic lower counts at each step, rounding down. After \(j\) steps the power of \(R\) is \(d-(d-1)\gamma^j\) with a fixed logarithmic loss since the exponent update is \(a\mapsto 1+\gamma a\). Taking \(j\) large enough proves the assertion. Failure probabilities sum to the stated bound after changing constants.

\end{proof}

On any finite cube, the support of a whole solution space is realized by a single vector avoiding its finitely many proper evaluation hyperplanes.

\section{A fixed energy and two changes of potential}\label{sec:fixed}

We use a two-site resampling calculation together with a full-sphere support estimate. The geometric and counting ingredients are related to the finite-volume arguments of Ganguly and Nachmias \cite[Proposition 3.1 and Lemma 3.7]{gangulynachmias}. The restriction to a finite observation is essential for treating eigenspaces of arbitrary dimension.

\subsection{A one-dimensional restriction}\label{sec:fixed-statement}

\begin{proposition}\label{prop:fixed}
Let \(Q_t=[-t,t]^d\cap\mathbb Z^d\), \(D=Q_{4n}\) and \(F=Q_n\). On \(D\) the potentials are independent and the mass of every atom of every law is at most \(q<1\). Off \(D\) the diagonal is fixed arbitrarily. Fix a real energy \(E\) before drawing these potentials and put \(W=\ker_{\ell^2}(H-E)\). Uniformly in the exterior and in \(E\), for \(n\ge2\),
\begin{equation}\label{eq:fixedprob}
 \mathbb P\bigl(\dim(W|_F)=1,\; \ev_x|_W\ne0\text{ for every }x\in F\bigr)
 \le C_{d,q}n^{-1/32}(\log n)^{d/4}.
\end{equation}
\end{proposition}

In fact the proof will give the stronger bound \(C_{d,q} n^{-1/16}(\log n)^{d/2}\) up to rapidly decaying exceptional probabilities. The estimate is translation-invariant. We first prove an auxiliary estimate for the equation with two sources, then derive Proposition~\ref{prop:fixed}.

\subsection{Empty balls for the forced equation}\label{sec:empty}

\begin{lemma}\label{lem:empty}
Throughout this section \(E\) is fixed. Let \(k,l\in F\) be distinct. Allow arbitrary real forcing coefficients in
\begin{equation}
(H-E)w\in\mathrm{span}\{\delta_k,\delta_l\},
             \qquad w\in\mathrm{Dom}(H).
\label{eq:forced}
\end{equation}
For \(z\in Q_{2n}\) and \(r\) large enough depending only on \(d\) and \(q\), \(r<n/4\), suppose \(k,l\) are outside the closed \(\ell^1\) ball of radius \(r\) about \(z\). The probability of any \(w\) as in \eqref{eq:forced} with nearest nonzero site to \(z\) at \(\ell^1\) distance exactly \(r\) is at most \(C e^{-c r}\). In what follows constants may depend on \(d\) and \(q\).

\end{lemma}

\begin{proof}
Let \(I,\Gamma,\Omega\) denote the sites at distance \(<r,=r,>r\) respectively. The restriction \(f\) of \(w\) to \(\Gamma\) lies in the space \(U\) cut out by
\[
       \sum_{x\in\Gamma,\ x\sim y} f(x)=0,\qquad |y-z|_1=r-1.
\]
The following determining-set argument gives the full-sphere version of \cite[Proposition 3.1]{gangulynachmias}. To see the bounds directly, for each \(1\le j\le L=\lceil r/d\rceil\), values at the set \(D_j\) of points of \(\Gamma\) with some absolute coordinate difference equal to \(j\) determine \(f\). For zero data, a slice with coordinate difference \(j\) in a fixed signed direction propagates zero to \(j+1\), by applying the equation one step inward from each site of that next slice. All other outer neighbors have difference \(j\) there. Continue outwards, for every signed direction. Every point belongs to at most \(d\) determining sets. Thus for a possible support \(S\subset\Gamma\) of size \(s\), the space \(U(S)\) supported inside \(S\) has dimension \(b\le ds/L\), and \(s\ge L/d\) if the space contains a nonzero vector. The number of possible such supports of size \(s\) is at most
\[
                   L(1+|\Gamma|)^{2ds/L}.
\]
Indeed, for a support choose \(j\) with \(|S\cap D_j|\le ds/L\), and record this intersection. In the space determined by allowing only that intersection on \(D_j\) the dimension is at most \(ds/L\). A zero set of a vector there is specified by a basis chosen from the coordinate functionals vanishing on that vector. Counting both records gives the displayed bound.

Fix one such \(S\). Let \(H_\Omega\) be the exterior compression and \(C=H_{\Omega,\Gamma}\). Define the random subspace
\[
             Y=\{(C^*h)|_S : h\in\ker_{\ell^2}(H_\Omega-E)\}
                \ \subset\mathbb R^S .
\]
With probability at least \(1-e^{-cs}\) we have \(\dim Y\le(1-\kappa)s\) for some \(\kappa>0\). To prove this, freeze the exterior except for sites touching \(S\), at most \(2ds\) variables in \(D\). For a row \(x\) of \(C^*|_S\), let \(G\) be its at most \(2d\) neighbors in \(\Omega\). After fixing the other variables, with probability at least \(((1-q)/2)^{2d}\) on \(G\) all exterior kernel vectors vanish on \(G\). Indeed draw two independent copies at each site. With probability at least \((1-q)^{|G|}\) the two values differ at every site. On this event choose an assignment minimizing the dimension of the \emph{restriction} of the kernel to \(G\). If an evaluation is nonzero, flipping there intersects the entire kernel with its zero hyperplane. To check this, pair any new kernel vector with an old one nonzero at the changed site and use self-adjointness. The restriction dimension then decreases by one. Uniform independent selection from the copies visits the minimizing assignment with probability at least \(2^{-|G|}\). This proves the claim even for an infinite kernel. Each row is therefore identically zero on \(Y\) with probability at least \(\rho_0=((1-q)/2)^{2d}\). The expected dimension is at most \((1-\rho_0)s\). A single change alters this dimension by at most one since both kernels share the kernel of evaluation in each. The bounded-differences inequality for the at most \(2ds\) independent variables, with Lipschitz constants one, gives the assertion with \(\kappa=\rho_0/2\).

Now condition on all potentials off \(S\). For \(f\in U(S)\) and \(y\in\mathrm{Dom}(H_\Omega)\) impose
\[
       (H_\Omega-E)y=-Cf+a\delta_k+b'\delta_l ,
\]
where \(a,b'\) vary over the reals. The resulting space \(Z\) of pairs \((f,(C^*y)|_S)\) has dimension at most \(b+2+\dim Y\), by first recording \(f,a,b'\) and considering the kernel of that record. Nothing requires the displayed equation to be solvable for every record. For large \(r\) on the preceding high-probability event the dimension is at most \((1-\kappa/2)s\).

There are no edges within \(\Gamma\). The remaining equations on \(S\) require
\[
            V_x f(x)=E f(x)-(C^*y)(x),
            \qquad f(x)\ne0,\qquad x\in S .
\]
For a space of dimension \(h\) the probability of feasibility is at most \(q^{\max(0,s-h)}\), taking \(0^0=1\). This is the atom version of \cite[Lemma 3.7]{gangulynachmias}. Reveal the variables one by one. If only one value at a coordinate is possible with \(f(x)\ne0\) in the current linear space, the probability is at most \(q\) for that step. If at least two values are possible, for every choice the new equation cuts the dimension by one, since an equation holding identically would force a unique value. If no value works the probability is zero. Induction on the remaining coordinates gives the bound, even dropping each past nonvanishing requirement after its step. Consequently the conditional probability is at most \(q^{\kappa s/2}\). Add the preceding exceptional probability and sum over supports using \(\log(1+|\Gamma|)=O_d(\log r)\) and \(s\ge L/d\). This proves the exponential bound. The estimate is at the prescribed energy.

For measurability, restriction dimensions can be tested by ranks of finite matrices from the spectral projection at \(E\), a measurable strong limit of \((1+j(H-E)^2)^{-1}\). For \eqref{eq:forced}, the solution space is the kernel of the closed operator obtained by dropping two output coordinates of \(H-E\), with the dropped coordinates replaced by zero. The difference is bounded of finite rank for each realization. Its kernel projection follows by applying the same strong limit to the self-adjoint block operator with that operator and its adjoint off-diagonal. All these families have a common core of finitely supported vectors with measurable action. Equivalently the existence events with finitely many variable sites are analytic projections of Borel sets and hence universally measurable.

\end{proof}

\subsection{The zero set for two separated sources}\label{sec:zeros}

Take \(r=\lceil K\log n\rceil\) sufficiently large. By a union bound over \(z,k,l\) Lemma~\ref{lem:empty} holds as a simultaneous exclusion of nearest distance \(r\) with probability at least \(1-O(n^{-10d})\). Use also the event of Lemma~\ref{lem:boundary} on which every solution of \eqref{eq:forced} has at most \(C n^{d-1/8}\) edges between zero and nonzero vertices in \(Q_{2n}\). Write \(B\) for the combined exceptional probability.

Suppose \(|k-l|_\infty>10r\) and both source coefficients in \eqref{eq:forced} are nonzero. On the good event, the number of zeros of \(w\) in \(F\) is at most
\begin{equation}
Z_n=C r^d (1+n^{d-1/8}).
\label{eq:zeros}
\end{equation}
To verify this, remove the two closed \(\ell^\infty\) boxes of radius \(r\) around the sources from \(Q_{2n}\). The remainder is connected by lattice edges. In any path through a removed box replace the crossing by a path on its outer layer at radius \(r+1\), connected since \(d\ge2\), inside \(Q_{2n}\) and disjoint from the other box. Some site in the remainder is nonzero. Otherwise cut \(w\) to the first removed box and extend by zero. Equations in and immediately outside that box would give a finitely supported solution with a single nonzero point source at \(k\). This is impossible. The sites one step past the leftmost and rightmost first-coordinate support points give two distinct nonzero residuals. Here the two layers beyond the box are zero by the assumed vanishing and separation.

The distance to the support is integer-valued and 1-Lipschitz on the connected remainder. It cannot equal \(r\) there by Lemma~\ref{lem:empty}, so it is everywhere less than \(r\). Every zero in \(F\) outside the removed boxes is consequently within \(r\) of a crossing edge in \(Q_{2n}\). Counting the sites near these edges and those inside the two boxes proves \eqref{eq:zeros}.

\subsection{The two-change identity}\label{sec:two-changes}

Draw two independent copies of each variable in \(F\), then choose uniformly and independently from each pair. Freeze the copies and all other potentials. Let \(J\) be the sites with distinct copies, and \(m=|F|\). Call a configuration a successful vertex if it satisfies the two conditions in Proposition~\ref{prop:fixed}. For a successful vertex choose \(u\in W\) nonzero on \(F\). Write \(\Delta_i\) for the nonzero change of the diagonal when flipping \(i\in J\). Form a simple undirected graph on \(J\), joining \(i\) to \(j\) if the vertex with those two bits changed is also successful.

For each edge \(ij\) choose a new solution nonzero on \(F\). Pairing with \(u\) shows its two residual coefficients against \(H-E\) have ratio \(1/u_i\) to \(-1/u_j\). Both are nonzero. Rescale it to a vector \(v_{ij}\) satisfying
\[
    (H-E)v_{ij}=\delta_i/u_i-\delta_j/u_j,\qquad
    v_{ij}(i)/u_i=-1/(\Delta_i u_i^2),\qquad
    v_{ij}(j)/u_j= 1/(\Delta_j u_j^2).
\]
Use these formulas for either ordering. Fix distinct \(k,l\) and a common neighbor \(i\). Then \(w_i=v_{ik}-v_{il}\) vanishes at \(i\) and has residual \(-\delta_k/u_k+\delta_l/u_l\). Self-adjointness, pairing \(v_{ik},v_{il}\) and canceling their equal normalized values at \(i\), gives
\[
              v_{il}(k)/u_k=v_{ik}(l)/u_l .
\]
Consequently
\[
              w_i(k)/u_k+w_i(l)/u_l
                    =1/(\Delta_k u_k^2)-1/(\Delta_l u_l^2).
\]
The right side is independent of \(i\). For any two common neighbors \(i,j\), \(w_i-w_j\) lies in \(W\) and is therefore a multiple of \(u\) on \(F\). The formula forces twice that multiple to be zero. One solution of \eqref{eq:forced} thus vanishes on every common neighbor. The rank-one restriction supplies the required common solution even for an infinite-dimensional global kernel.

\subsection{Counting successful configurations}\label{sec:counting}

At any successful vertex outside the exceptional event the graph has at most \(Z_n\) common neighbors for every pair at distance greater than \(10r\). The \(O(mr^d)\) remaining ordered pairs have at most \(m\). Thus for degrees \(d_i\),
\[
          \sum_i d_i(d_i-1)\le m^2 Z_n+O(m^2r^d).
\]
Cauchy--Schwarz gives
\[
             m^{-2}\sum_i d_i \le C\sqrt{(1+Z_n)/m}.
\]
Let \(T\) average single flips on \(J\) for each fixed set of copies, with \(T\) the identity if \(J\) is empty. This operator on all samples is self-adjoint and preserves constants. Let \(g\) be the indicator of success and \(p=\mathbb E g\). Except on an event of probability \(e^{-cm}\), we have \(|J|\ge(1-q)m/2\) by independence and the atom bound. On that event of large \(J\), the conditional probability of success after two random flips from a successful vertex is \(|J|^{-1}+\sum_i d_i/|J|^2\), where the first term accounts for flipping the same site twice. Therefore
\[
 p^2\le\|Tg\|_2^2=\langle g,T^2g\rangle
 \le Cp\left(m^{-1}+\sqrt{(1+Z_n)/m}\right)+B+e^{-cm}.
\]
In particular
\[
               p\le C n^{-1/16}(\log n)^{d/2}+\sqrt B +e^{-cm/2}.
\]
The exceptional probabilities decay faster than the needed power, so this proves Proposition~\ref{prop:fixed}. All probabilities concern only finitely many variables after freezing the exterior. In applications we select \(E\) from an observation independent of the potentials on \(D\). In particular one may require full proportionality on \(D\), predict \(E\) by a surviving observer annihilating \(D\), and then apply the bound to its inner \(F\).

\section{Point spectrum}\label{sec:point}

We first prove the point-spectrum conclusions of Theorem~\ref{thm:simplicity} directly. This discrete observation also motivates the spectral-measure argument in the next section.

\subsection{Local estimates and the finite observation}
Use the following consequences of Lemmas~\ref{lem:boundary} and \ref{lem:growth} and Proposition~\ref{prop:fixed}.
\begin{itemize}
\item On \(Q_{2N}\), with superpolynomially small failure probability, every solution at every real energy, even with two omitted equations, has at most \(C N^{d-1/8}\) edges from zero to nonzero. For a solution space use one vector avoiding all proper evaluation kernels on this finite cube.
\item On \(Q_N\), every solution nonzero on a fixed nonempty finite set \(K\) uses at least \(N^{d-\epsilon}\) sites for any fixed \(\epsilon>0\) with superpolynomially small failure probability. Apply Lemma~\ref{lem:growth} at exponent \(\epsilon/2\) to the translates of \(Q_{\lfloor N/2\rfloor}\) centered on \(K\).
\item Given the exterior of \(D=x+Q_{4n}\) and a real energy fixed before drawing the potentials on \(D\), the probability that \(W=\ker(H-E)\) has a one-dimensional restriction to \(F=x+Q_n\) and is active everywhere on \(F\) is at most \(C n^{-1/32}\) for large \(n\), by the stronger bound in Section~\ref{sec:counting}.
\end{itemize}
\subsection{A quantitative observation of multiplicity}\label{sec:point-proof}

Fix a nonempty finite \(K\). For a real energy \(E\), put \(W_E=\ker(H-E)\). Label each active site by the line of its evaluation functional on \(W_E\). An energy qualifies if some two-plane of its eigenspace has squared norm on \(K\) at least half the global squared norm on every vector of the plane. Even the one-vector list has size at most \(2|K|\), since unit eigenvectors at distinct energies are orthogonal. The finite lists can be enumerated measurably from rational quantiles of the sum of site measures on \(K\), retaining each atom once. Whether an energy qualifies is read from the two largest eigenvalues of the compressed projection onto its eigenspace, and the one-vector observation from the largest eigenvalue.

Sum over qualifying energies. Edges in \(Q_{2N}\) joining an active and an inactive site have expected total \(O_K(N^{d-1/8})\) by Lemma~\ref{lem:boundary} and the trivial volume bound on exceptional samples. The same holds for neighboring active sites \(i,j\) with distinct labels. In fact resample \(i\) independently. With conditional probability at least \(\rho\) it changes, and then the new space at the same energy is precisely \(W_E\cap\ker\ev_i\). Pair the two equations against one another to obtain the inclusion, then use persistence of old solutions vanishing at \(i\). A line of the qualifying plane survives, and \(j\) remains active while \(i\) becomes inactive. Sum the bound over \(i\) using invariance in law separately at each \(i\) and the one-vector list. This bounds the claimed expected total.

Set \(n=\lfloor N^{1/(16d)}\rfloor\). For every \(x\in Q_N\), put \(D=x+Q_{4n}\) and \(F=x+Q_n\). An active site whose box \(D\) fails to be entirely active with one label lies within distance \(4n\) in maximum norm of a counted edge. Each edge costs \(O_d(n^d)\) centers. Thus the expected number of these sites counted with energy multiplicities is \(O_K(N^{d-1/16})\).

For any remaining \(x\) a line of the qualifying plane vanishes on all of \(D\) by restriction rank one, and persists on setting the potentials there to zero. The one-vector list of this changed operator is determined by the exterior alone. Condition on that exterior and apply the stronger form of Proposition~\ref{prop:fixed} at each of its at most \(2|K|\) energies, testing only \(F\). This gives expected total at most \(C_K N^d n^{-1/32}\). In all,
\[
 \mathbb E\sum_{E\ {\rm qualifying}}\#(S_E\cap Q_N)
                     \le C_K N^{d-\eta},\qquad \eta=1/(512d),
\]
where \(S_E\) is the active set. Take \(\epsilon=\eta/2\) in Lemma~\ref{lem:growth} in the form above. The probability of a qualifying energy tends to zero. The event itself is independent of \(N\). Exhaust by finite \(K\), since on any two-plane the finite-coordinate projections approximate the identity uniformly on its unit sphere. This proves point simplicity.

For one deterministic \(E\), almost surely the kernel is at most a line, so all its active sites already have the same label. Repeat the count with this singleton list, using the boundary estimate and fixed \(E\) directly, to exclude any solution in the kernel nonzero on \(K\). Exhaust \(K\) again. This also proves atomlessness of each expected site spectral measure.

\section{Singular spectral multiplicity}\label{sec:singular}

The singular continuous part requires an observation expressed in spectral measures. We first show a uniform fixed-energy activity bound for solutions with a symmetric linear boundary relation and then obtain such a relation from matrix spectral densities with respect to a common singular reference measure.

\subsection{A box with a symmetric boundary relation}\label{sec:symmetric-boundary}

Let \(D=x+Q_{4N}\), \(B\) its inner vertex boundary, \(A_D\) its adjacency. Fix \(E\) real and a real subspace \(L\subset\mathbb R^B\oplus\mathbb R^B\) isotropic for
\[
             ((f,g),(f',g'))\longmapsto f^Tg'-g^Tf'.
\]
All this is fixed before drawing the potentials on \(D\). Define \(W\) as the real space of solutions
\begin{equation}
(A_D+V_D-E)u=\iota_B g,\qquad (u|_B,g)\in L,
\label{eq:relation}
\end{equation}
where \(\iota_B\) extends by zero. 
\begin{lemma}\label{lem:boundary-relation}
For the solution space \(W\) of \eqref{eq:relation}, uniformly in \(L\) and \(E\),
\begin{equation}
\Pr(\ev_x|_W\ne0)\le C N^{-\delta},
                    \qquad \delta=1/(1024d).
\label{eq:activity}
\end{equation}

\end{lemma}

\begin{proof}
First extend Proposition~\ref{prop:fixed} to this boundary condition. For any two vectors obeying the boundary rule and with residuals supported strictly inside \(D\) apart from the boundary terms, pairing the equations cancels the two boundary terms by isotropy. Thus changing one interior potential at an active site intersects \(W\) with its evaluation kernel, exactly as for a self-adjoint operator. For two changes the same cancellation gives both normalized source identities in Section~\ref{sec:two-changes}. Linear combinations obey the same rule. On deleting any interior ball together with its sphere, use the same boundary condition on the outer box and the induced adjacency on the remaining sites. It still has the pairing identity. The exterior kernel \(Y\) calculation of Lemma~\ref{lem:empty} uses only this identity, the common subspace of vectors vanishing at a changed site, and independent variables in the layer just outside the sphere. The count of traces with two arbitrary sources uses only linearity. The support argument in Section~\ref{sec:zeros} takes place strictly inside the box. Thus the whole estimate there applies to any smaller test box \(z+Q_{4n}\) strictly inside \(D\), conditioning on its complement. Equivalently one may keep \(D\) throughout that proof, with the two forcing sites in \(z+Q_n\) and all required spheres and layers inside \(z+Q_{4n}\). The pairing argument holds for every isotropic boundary relation.

To prove \eqref{eq:activity}, count active sites in \(x+Q_N\) at this one fixed \(E\). Expected edges in \(x+Q_{2N}\) from active to inactive number \(O(N^{d-1/8})\) by Lemma~\ref{lem:boundary}. For an edge of nonproportional active evaluations, resampling its first site makes it such a crossing with probability at least \(\rho\). There is no need to preserve any additional observation for a fixed \(E\). Thus the same expected bound holds for those edges. With \(n=\lfloor N^{1/(16d)}\rfloor\), at most \(O(n^d N^{d-1/8})\) sites in expectation can be active without their \(Q_{4n}\) being entirely active with proportional evaluations. The rest cost \(O(N^d n^{-1/32})\) in expectation by the preceding extension of Proposition~\ref{prop:fixed}. The total is \(O(N^{d-1/(512d)})\). If \(x\) is active, Lemma~\ref{lem:growth} at \(\epsilon=\delta\) forces at least \(N^{d-\delta}\) active sites except with superpolynomially small probability. Markov'\(s\) inequality proves \eqref{eq:activity}.

\end{proof}

\subsection{A common boundary condition for a singular reference}\label{sec:common}

Freeze all potentials off \(D\). Let \(\nu\) be any finite positive measure singular to Lebesgue measure, chosen independently of the remaining potentials, possibly using this exterior. For each interior assignment \(a\) let \(M^a\) denote the matrix of spectral measures on the coordinate vectors in \(D\). Write \(P^a=dM^a/d\nu\) for the matrix density of the absolutely continuous part \emph{relative to \(\nu\)}. The following is the required conditional estimate.

\begin{proposition}\label{prop:overlap}
\begin{equation}
\int \Pr_a(P^a_{xx}(E)>0)\,d\nu(E)
                               \le C N^{-\delta}\nu(\mathbb R).
\label{eq:overlap}
\end{equation}

\end{proposition}

\begin{proof}
For two assignments \(a,b\) let \(R_a(z)=(H_a-z)^{-1}\), \(G_a(z)=\iota_D^*R_a(z)\iota_D\), and \(\Delta=V_D^b-V_D^a\). For \(z=E\pm i\eta,\ w=E\pm i\eta\) the finite perturbation identity is
\[
 G_a(z)\Delta G_b(w)=G_a(z)-G_b(w)
                  -(z-w)\iota_D^*R_a(z)R_b(w)\iota_D .
\]
The same domain works since \(a,b\) differ on finitely many sites. Take the alternating sum in the two independent signs and divide by \((2i)^2\). The single resolvent terms disappear. The left side becomes \(\Im G_a(E+i\eta)\Delta\Im G_b(E+i\eta)\), with real symmetric imaginary parts. Each entry on the right is bounded by a constant times
\[
        \sqrt{\Im G_{a,ii}(E+i\eta)\,\Im G_{b,jj}(E+i\eta)},
\]
using \(\eta\|R_a(E\pm i\eta)\delta_i\|^2=\Im G_{a,ii}(E+i\eta)\) and \(|z-w|\le2\eta\).

Let \(p_\eta(E)=\int\eta((s-E)^2+\eta^2)^{-1}d\nu(s)\). At \(\nu\)-almost every \(E\) it diverges and \(\Im G_a/p_\eta\to P^a\), likewise for \(b\). Indeed differentiate Lebesgue measure and the finitely many scalar spectral measures against \(\nu\) on centered intervals, using polarization for signed entries. The reciprocal density of Lebesgue measure gives \(\nu([E-\eta,E+\eta])/\eta\to\infty\). For the ratios integrate the centered-interval comparisons against the negative radial derivative of the Poisson kernel out to a fixed small radius, with the endpoint value times the interval mass. The further tails cost \(O(\eta)\) for finite measures. Dividing the product identity by \(p_\eta^2\) therefore gives
\begin{equation}
P^a\Delta P^b=0 .
\label{eq:cancel}
\end{equation}
For each \(a\), columns \(u\) of \(P^a\) solve the interior equation by the spectral theorem on finitely supported vectors, including for unbounded potentials. Put \(g=((A_D+V_D^a-E)u)|_B\). For a column \(v\) of \(P^b\) with residual \(h\), \eqref{eq:cancel} says
\[
                   (u|_B)^T h-g^T(v|_B)=u^T\Delta v=0 .
\]
In particular \eqref{eq:cancel} uses a common singular reference even when the two maximal spectral types have different null sets.

Take independent \(a,b\) from the conditional product law. By Fubini, for \(\nu\)-a.e. \(E\) the pairing vanishes for almost every pair of assignments and every pair of columns. At this fixed \(E\) take the probability distribution of the boundary pairs obtained by drawing \(a\) and a uniformly chosen column. Its closed support is pairwise isotropic by continuity of the bilinear form and independence of the two draws. Its linear span is therefore one deterministic isotropic subspace \(L\) containing every column pair for almost every \(a\). It can depend on the exterior, \(E\) and the law, and is fixed as \(a\) varies. We need no measurable choice of \(L\) because \eqref{eq:activity} is uniform and applied pointwise in \(E\). A positive \(P^a_{xx}\) now gives activity at \(x\) in \eqref{eq:relation}. Integration proves \eqref{eq:overlap}.

\end{proof}

\subsection{A finite observation of singular multiplicity}\label{sec:observation}

For each sample represent the spectral theorem over the finite maximal type \(\tau=\sum_i c_i\mu_i\), with strictly positive summable deterministic weights and \(\mu_i\) the site spectral measures. Write \(v_i(E)\) for the coordinate vectors in each fiber. Their Gram entries are the matrix densities relative to \(\tau\). They span the fibers densely almost everywhere. They satisfy the lattice equation as vector identities simultaneously at all sites by applying the spectral representation to each basis vector in the domain. The Gram matrices are real symmetric so one can use the real form. Equivalently all ranks, angles and norms below are read from the Gram matrices. All measure kernels used here admit jointly measurable versions, using spectral measures from the finite-vector core, centered interval ratios along a countable sequence and the divergence set for the singular part. In particular conditional integration of \eqref{eq:overlap} against an exterior-dependent spectral measure is legitimate.

For a fixed nonempty finite \(K\) let \(M_K(E)\) be this Gram matrix on \(K\). Write
\[
      dT_K=\operatorname{tr}(M_K)\,d\tau_s,\qquad
      d\Lambda_K=\lambda_2(M_K)\,d\tau_s ,
\]
where \(s\) denotes the singular part relative to Lebesgue and \(\lambda_2\) the second largest eigenvalue, zero for size one. Both masses are bounded by \(|K|\). An active site has \(v_i(E)\ne0\). Give it the label of its line. A scalar functional on the fiber avoiding the finitely many active hyperplanes realizes the support on any given finite box.

For a finite site set \(D\) let \(\mathcal C_D\) be the reducing cyclic space generated by its coordinate vectors under bounded spectral functions. Its fibers are the spans of the \(v_i\) for \(i\in D\). This follows by closing finite sums with bounded measurable scalar coefficients, using truncation of the coefficients of a measurable least-squares solution. Its orthogonal complement is reducing and unchanged under any perturbation supported on \(D\), since that perturbation kills the complement. The restriction there remains identical, including its spectral projections. Let \(\sigma_{K,D}\) be the singular trace measure of the \(K\) vectors projected to that complement. It is the same before and after the change. On any set of energies where the \(D\) span has dimension at most one,
\begin{equation}
d\Lambda_K\ \le\ d\sigma_{K,D}\ \le\ dT_K .
\label{eq:survival}
\end{equation}
Indeed projecting off one line subtracts a positive matrix of rank at most one from \(M_K\), and the trace left is at least the second eigenvalue. The upper bound is valid everywhere, and remains true for the changed sample with its own \(T_K\). This is the measure that survives an arbitrary block change.

\subsection{Edge counts and the exterior-dependent reference}\label{sec:singular-proof}

By Lemma~\ref{lem:boundary} the expected integral against \(\Lambda_K\) of the number of active-inactive edges in \(Q_{2R}\) is \(O_K(R^{d-1/8})\), using \(|K|\) for the mass and the trivial volume bound on exceptional samples. This holds also against \(T_K\).

For distinct neighboring active lines \(i\) and \(j\), resample \(i\). On a nonzero change, the two singular site measures at \(i\) are mutually singular. Indeed their scalar resolvents are \(m\) and \(m/(1+t m)\) with real \(t\ne0\). At almost every energy for the old singular measure \(\Im m\to\infty\), so the new resolvent has finite limit there, whereas its own singular measure lies on divergence. On the old event of distinct active lines, \(\Lambda_K\) is absolutely continuous with respect to the old singular \(i\)-measure and also with respect to the singular measure of the projection of \(j\) to \(\mathcal C_{\{i\}}^\perp\), since both densities are positive there. The latter projected measure is unchanged and dominated by the new \(j\)-measure. Thus for \(\Lambda_K\)-almost every energy in this event, in the new sample \(i\) is inactive and \(j\) active. More explicitly \eqref{eq:survival} dominates that restricted \(\Lambda_K\) by the new \(T_K\), so all new fiber statements are read on its own spectral type. This yields the bound by the new \(T_K\)-mass of the corresponding oriented crossing. Average over the independent replacement, whose chance of differing is at least \(\rho\), then sum over \(i,j\). Invariance of the marginal law for each separate replacement proves the same expected bound for all differently labeled active edges against \(\Lambda_K\).

Set \(N=\lfloor R^{1/(16d)}\rfloor\). The expected integral against \(\Lambda_K\) of the number of active \(x\in Q_R\) whose \(D=x+Q_{4N}\) fails to have just one active label everywhere is \(O_K(R^{d-1/16})\). Every such box contains a counted edge, and each edge costs \(O(N^d)\) centers. On the other boxes take as \(\nu\) in Proposition~\ref{prop:overlap} the singular trace \(T_K\) of the sample with the potential set to zero throughout \(D\). This depends only on the exterior. By \eqref{eq:survival} the old \(\Lambda_K\) restricted to this one-label event is dominated by \(\nu\). There it is also absolutely continuous with respect to the old site measure at \(x\) because \(x\) is active. A measure dominated by \(\nu\) and absolutely continuous with respect to that site measure lives where its density \(P^a_{xx}\) relative to \(\nu\) is positive, by Lebesgue decomposition. Consequently the expected contribution for this center is bounded by \(C |K|N^{-\delta}\) from \eqref{eq:overlap}. Summing gives
\[
 \mathbb E\int \#\{x\in Q_R:v_x(E)\ne0\}\,d\Lambda_K(E)
                  \le C_K(R^{d-1/16}+R^d N^{-\delta}).
\]
At \(\Lambda_K\)-almost every \(E\) some site of \(K\) is active. Using Lemma~\ref{lem:growth} on translates centered in \(K\), for any fixed \(0<\epsilon<\delta/(16d)\) the integrand is at least \(R^{d-\epsilon}\) except on samples of probability going to zero. The exceptional samples cost at most \(|K|\) each in total measure. Division and passage to the limit give \(\mathbb E\Lambda_K(\mathbb R)=0\). Exhausting the lattice by finite \(K\) shows that almost surely the singular fibers have dimension at most one, proving Theorem~\ref{thm:simplicity}.

\section{Randomness of zero spatial density}\label{sec:sparse}

We now construct the set in Theorem~\ref{thm:sparse}. All estimates used in the singular-multiplicity proof are uniform in the prescribed exterior. By placing growing randomized layers across the positive first-coordinate direction, we can use these local estimates to control solutions observed on an arbitrary fixed finite set.

Fix the dimension and set
\[
 \delta=1/(1024d),\qquad \beta=\delta/(16d),\qquad
 \alpha=1-\beta/(8d),\qquad R_j=2^j,\quad L_j=\lfloor R_j^\alpha\rfloor .
\]
For all sufficiently large \(j\) include in \(S\) the finite rectangular regions
\[
       |x_1-R_j|\le 10L_j,\qquad
              \max_{2\le i\le d}|x_i|\le 2R_j
\]
and no other sites. They eventually have disjoint first-coordinate projections. Up to radius \(R\) in maximum norm the total volume is \(O(R^{d-1+\alpha})\) by a geometric series. Consequently \(|S\cap Q_R|/|Q_R|=O(R^{\alpha-1})\to0\).

\subsection{Uniform local estimates on the layers}\label{sec:sparse-local}

Fix the observation set \(K\) of Section~\ref{sec:observation}. Write \(S_E\) for the active sites of its spectral representation, with activity defined by all site vectors, even if the observed mass on \(K\) vanishes. For any \(z+Q_{4L}\subset S\),
\begin{equation}
\mathbb E\int |S_E\cap(z+Q_L)|\,d\Lambda_K(E)
                                    \le C_K L^{d-\beta}.
\label{eq:sparse-multiplicity}
\end{equation}
This is the edge and box count of Section~\ref{sec:singular-proof}, translated to \(z\). All resampled vertices lie in \(z+Q_{2L}\), all smaller boxes fit in \(z+Q_{4L}\), and \(K\) need not lie there. The weight is always the original second eigenvalue measure on \(K\). All estimates are uniform in the frozen exterior.

For disjointness take any fixed finite singular measure \(\nu\) independent of the draw, normalized to mass at most one. Let \(d\mu_i/d\nu\) denote the density of the part of the \(i\)-th site measure absolutely continuous relative to \(\nu\), and \(S'_E\) the sites where this is positive. By Proposition~\ref{prop:overlap} applied at each site of \(z+Q_L\) with inner scale \(\lfloor L/2\rfloor\),
\begin{equation}
\mathbb E\int |S'_E\cap(z+Q_L)|\,d\nu(E)
                                      \le C L^{d-\delta}.
\label{eq:sparse-ref}
\end{equation}
Here the required outer box fits in \(z+Q_{4L}\). For \(\nu\)-almost every energy where any density is positive, the corresponding matrix densities give fiber vectors satisfying the lattice equation simultaneously everywhere. Indeed one may use the spectral representation against \(\tau+\nu\) or rescale the old fiber vectors by the square root of the density of the \(\nu\)-absolutely continuous part of the maximal type. Thus in both counts the active set can be tested by a scalar solution on any prescribed finite set.

\subsection{Passing through a randomized layer}\label{sec:sparse-proof}

Write \(R=R_j,\ L=L_j\). A scalar solution nonzero somewhere on \(K\) must be nonzero at a site \(y\) with
\[
        R\le y_1\le R+1,\qquad \|y_{\perp}\|_\infty\le R+C_K
\]
for large \(R\). Indeed, from a nonzero value at \(x\) use the equation at \(x+e_1\). At least one of \(x+e_1,x+2e_1,x+e_1\pm e_i\) for \(i\ge2\) must be nonzero, since the other term is the value at \(x\). Move forward this way. Transverse displacement per unit of first-coordinate progress is at most one. This works for fiber-valued equations as well.

Cover this two-plane strip by \(O_K((R/L)^{d-1})\) translates of \(Q_{\lfloor L/2\rfloor}\) whose concentric \(Q_{4L}\) fit in \(S\). A regular grid of centers at first coordinate \(R\) with transverse spacing \(\lfloor L/2\rfloor\) suffices. By Lemma~\ref{lem:growth} simultaneously for all possible \(y\), nonvanishing there forces at least \(cL^{d-\beta/4}\) active sites in one of the corresponding \(Q_L\), except on samples of probability tending to zero. Use the centered radius \(\lfloor L/2\rfloor\) at \(y\) and a union bound over polynomially many \(y\). The same assertion applies to either set of fiber vectors above, taking a scalar component nonzero at \(y\).

The whole mass of \(\Lambda_K\) is on energies active somewhere on \(K\). For \eqref{eq:sparse-ref} restrict to energies where \(S'_E\) meets \(K\). Sum the local bounds and divide by the lower count. In either case the expected mass in question is at most
\[
                  o(1)+C_K(R/L)^{d-1}L^{-3\beta/4}=o(1),
\]
because \((1-\alpha)(d-1)<3\alpha\beta/4\). The exceptional cost uses only the deterministic total mass bound. Hence \(\Lambda_K=0\) almost surely for every \(K\) in a countable exhaustion. This proves simplicity. The second calculation gives zero \(\nu\)-absolutely continuous part for every site almost surely. A strictly positive summable mixture of site measures is therefore orthogonal to \(\nu\).

Condition now on one realization and use its singular maximal type for \(\nu\) in the other. Measurability follows from the measure kernels and interval ratios in Section~\ref{sec:observation}. This proves the disjointness assertion. With \(\nu\) a point mass this also excludes any prescribed eigenvalue almost surely. This completes the proof of Theorem~\ref{thm:sparse}.

\appendix
\section{Exact finite algebra checks}\label{app:checks}

The accompanying Python script \texttt{check.py} uses exact rational arithmetic in SymPy. In a five-dimensional matrix model it enumerates the ten successful sign assignments, the sixty directed incidences of two-flip edges, and forty nontrivial common-neighbor comparisons. It verifies the two-source equations and the equality of the normalized differences in Section~\ref{sec:two-changes}. A second test uses two four-dimensional real symmetric matrices that differ diagonally, compresses their resolvents to the first three coordinates, and checks twelve mixed-sign identities and three alternating sums at rational spectral parameters. Run \texttt{python check.py} from the expanded source archive to reproduce the output in \texttt{CHECK.txt}. The analytic estimates are established in the body of the paper.

\end{document}